\documentclass[11pt,reqno]{amsart}
    \usepackage[T1]{fontenc}
    \usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
    \usepackage[a4paper,margin=29mm]{geometry}
    \usepackage[hidelinks]{hyperref}
    \newtheorem{theorem}{Theorem}
    \makeatletter
\renewcommand{\paragraph}{%
  \@startsection{paragraph}{4}{\z@}{\z@}{-\fontdimen2\font}%
    {\normalfont\bfseries}}
\makeatother
    \newtheorem{corollary}[theorem]{Corollary}
    \newtheorem{proposition}[theorem]{Proposition}
    \newcommand{\F}{\mathbb F_2}
    \newcommand{\TV}{\operatorname{TV}}
    \newcommand{\E}{\mathbb E}
    \newcommand{\Ans}{\operatorname{Ans}}

    \title[Perfect classical CDS with polynomial resources]{Perfect classical conditional disclosure of secrets with polynomial communication and shared randomness}

\author[Kevin Bogner and Philip Verduyn Lunel]{%
  Kevin Bogner\textsuperscript{1} and Philip Verduyn Lunel\textsuperscript{2}\\
  \NoCaseChange{\normalfont\small
    \textsuperscript{1}COSIC, KU Leuven, Belgium}\\
  \NoCaseChange{\normalfont\small
    \textsuperscript{2}National University of Singapore, Singapore}}
\thanks{Email: \texttt{kevin.bogner@kuleuven.be} and \texttt{phvlunel@nus.edu.sg}.}

    \date{Draft of December 10, 2026}
    
\begin{document}
    \begin{abstract}
For every predicate $f$ on two $n$-bit inputs, we give a perfect classical conditional disclosure of secrets (CDS) protocol for a one-bit secret. The protocol communicates $O(n^{24})$ bits in total and uses $O(n^{24})$ shared random bits. Ragavan's many-server PIR gives $O(\log n)$ one-bit answers whose XOR is $1\oplus f(x,y)$. We use these answers as instructions for labeling the vertices of a cycle with bits: as we cross each edge, its answer tells us whether to keep the current bit or flip it. The instructions are consistent around the cycle exactly when $f(x,y)=1$.

Alice knows the answer on one randomly chosen edge. She samples a random labeling conditioned on obeying the instruction at that edge (a \emph{pulse}) or disobeying it (a \emph{background}). The referee can check every edge. On a yes-input, a pulse passes all checks with inverse-polynomial probability because the cycle has logarithmic length, while a background always fails at least one check. On a no-input, every labeling fails some check, and hiding one pulse among polynomially many independent backgrounds makes the referee's full transcript distribution close to that for backgrounds alone. This gives polynomial-cost CDS with constant error. A separate theorem makes any such classical protocol perfect with an $O(n)$ factor in total cost, using error reduction and Grinko's exact privacy repair. We also give the corresponding conversion for quantum secrets. We formalized these results in Lean.
\end{abstract}
    \maketitle
    
    \begin{center}
    \begin{minipage}{0.96\linewidth}
    \hrule height 0.6pt
    \vspace{0.65em}
    {\large\bfseries AI disclosure and development of the proof\par}
    
    \noindent This draft grew out of a research conversation with OpenAI's Codex (Astra 6.2). The AI helped develop the protocols, derive the correctness and privacy bounds, and write the proofs and exposition. We also used AI to check individual proof steps. We hope these two reductions provide a starting point for further work on classical CDS. We welcome feedback and independent checks of the proofs.
    
    \noindent We began with May's polynomial quantum disclosure protocol \cite{may} and asked whether a classical referee could detect a pulse hidden among backgrounds. Our first construction used known matching vector families following the construction of \cite{liu2017conditional}. We learned how to extend the construction to include matching vector families when the modulus had more than two distinct prime factors. For example, for modulus $30=2\cdot3\cdot5$, the element $3\in\mathbb F_{31}^{\times}$ has order exactly $30$. Raising it to a matching-vector inner product lets us interpolate a polynomial that selects Bob's entry. For each fixed $r\ge 2$, matching vectors over a modulus with $r$ distinct prime factors gave a perfect classical CDS protocol on $n$-bit inputs whose total communication and shared randomness was at most $2^{O_r(n^{1/r}(\log n)^{1-1/r})}$ bits, which scaled as $2^{2^{O(\sqrt{\log n})}}$ for a suitable $r$. But this result is fully superseded by this paper.
    
    \noindent The new work on two-server PIR by Ragavan \cite{ragavan} and by Ball, Podolskii and Prior \cite{bpp} led us to revisit that step. The result we use is Ragavan's \emph{many-server} theorem \cite[Thm.~7.17]{ragavan}. It supplies a short list of bits whose XOR selects Bob's entry directly. With that list in place of the matching-vector interpolation, the pulse and background construction has polynomial cost.

    \noindent The Lean formalization is available at \url{https://github.com/kevinbogner/polynomial-CDS}.
    \vspace{0.65em}
    \hrule height 0.6pt
    \end{minipage}
    \end{center}

    \section{Introduction}

Gertner, Ishai, Kushilevitz, and Malkin introduced \emph{conditional disclosure of secrets} (CDS) in their work on private information retrieval~\cite{gikm}. The setting is as follows. Alice holds an input $x$ and a secret bit $s$, and Bob holds an input $y$. They share randomness and each send one message to a referee who already knows $x$ and $y$. For a public predicate $f$, the referee should recover $s$ whenever $f(x,y)=1$. Whenever $f(x,y)=0$, the distribution of the two messages should be the same for either value of $s$. How much communication and shared randomness does this require?

For any predicate on two $n$-bit inputs, there is a simple protocol of exponential cost. Alice and Bob share an independent random bit $r_z$ for each possible input $z\in\{0,1\}^n$ of Bob. Alice sends the referee the table
\[
    \bigl(r_z \oplus (s\cdot f(x,z))\bigr)_{z\in\{0,1\}^n},
\]
and Bob sends just $r_y$. The referee can then unmask the entry at position $y$ to obtain $s\cdot f(x,y)$. Every other entry is hidden by an independent pad. This gives perfect CDS using $2^n+1$ communicated bits and $2^n$ shared random bits.

For general predicates, Liu, Vaikuntanathan, and Wee gave a
subexponential upper bound of $2^{O(\sqrt{n\log n})}$ on
communication~\cite{lvw}. More recently, Ragavan obtained a
quasipolynomial communication bound of $2^{O((\log n)^2)}$
\cite[Cor.~10.18]{ragavan}. Ball, Podolskii, and Prior obtained the same bound on both communication and shared randomness for perfect CDS~\cite[Cor.~32]{bpp}.

For several classes of predicates, polynomial communication and shared randomness were already known. For example, the construction of Ishai and Kushilevitz~\cite{ik} gives polynomial-cost CDS whenever $f$ is computed by a polynomial-size modulo-$p$ branching program for a fixed prime $p$~\cite[Thm.~41]{abmsv}. This covers deterministic logspace and, more generally, the nonuniform modular counting class $\mathsf{Mod}_p\mathsf{L}/\mathrm{poly}$. We show that every predicate on two $n$-bit inputs admits perfect classical CDS with polynomial communication and shared randomness. Combining the two reductions, we obtain a perfect classical CDS protocol for every predicate on two $n$-bit inputs that discloses a one-bit secret using $O(n^{24})$ bits of total communication and $O(n^{24})$ shared random bits.
    
    \section{Two statements}
    Fix $n\ge1$ and a public predicate $f:\{0,1\}^n\times\{0,1\}^n\to\{0,1\}$. Alice has $x$ and one secret bit $s$. Bob has $y$. They share a uniform string of $r$ independent fair bits, hidden from the referee, and each sends one classical message directly to the referee. We count their combined fixed message length $c$. The referee knows $x,y$ and $f$. All algorithms may depend on the truth table of $f$, and local computation and public descriptions are unrestricted. Sender randomness can be placed on the shared tape even when only one party uses it. We use deterministic decoding.
    
    For $f(x,y)=1$, the correctness error is the maximum over $s$ of the probability of decoding the wrong bit. For $f(x,y)=0$, the privacy error is $\TV(\rho_0,\rho_1)=\frac12\sum_z|\rho_0(z)-\rho_1(z)|$, where $\rho_s$ is the law of the referee's \emph{entire} transcript at this fixed input pair. We require bounds for every input pair. Perfect CDS means that both errors are zero.
    
    We first show that polynomial communication and shared randomness suffice if we allow a small constant error in both correctness and privacy.

\begin{theorem}[Approximate disclosure]\label{thm:approx}
There is a polynomial $p$ such that every predicate $f$ on two $n$-bit inputs admits a classical one-bit CDS protocol with correctness and privacy errors at most $1/100$ that communicates at most $p(n)$ bits and uses at most $p(n)$ shared fair bits.
\end{theorem}

We can eliminate both errors entirely. In fact, the conversion applies to \emph{any} classical one-bit CDS protocol satisfying the same error bounds, regardless of how the protocol is constructed.

\begin{theorem}[From constant error to zero error]\label{thm:exact}
Suppose a classical one-bit CDS protocol for $f$ communicates $c$ bits,
uses $r$ shared fair bits, and has correctness and privacy errors at most
$1/100$. Then $f$ admits a perfect classical one-bit CDS protocol in one
simultaneous round with $O(nc)$ bits of communication and $O(n(c+r))$
shared fair bits.
\end{theorem}

Applying Theorem~\ref{thm:exact} to the protocol of Theorem~\ref{thm:approx} preserves polynomial communication and shared randomness. We therefore obtain perfect disclosure for every predicate.

\begin{corollary}\label{cor:main}
Every predicate on two $n$-bit inputs admits perfect classical one-bit CDS with polynomial communication and polynomial shared randomness.
\end{corollary}
    
    \subsection*{Relation to the sources}
    Ragavan \cite[Thm.~7.17]{ragavan} supplies the many-server PIR used in Section~\ref{sec:pulse}. His two-server results also give a quasipolynomial CDS bound by a different reduction \cite[Cor.~10.18]{ragavan}. Ball, Podolskii and Prior give improved PIR and private simultaneous messages, and obtain perfect CDS with quasipolynomial communication and randomness by privately evaluating $s\land f(x,y)$ \cite[Cor.~32]{bpp}. The polynomial bound below uses the short \emph{list of one-bit answers} in Ragavan's many-server construction. The pulse placed at a hidden position among backgrounds is drawn from Alex May's quantum disclosure protocol \cite[\S3.3]{may}. Here the pulse and background are distributions on classical vertex labels. The amplification proof builds on classical CDS error reduction \cite[Thm.~3]{aarv} and on Dmitry Grinko's exact privacy repair for quantum messages \cite[Lem.~7]{grinko}. 
    
    \section{Approximate CDS from a pulse and backgrounds}\label{sec:pulse}
In this section we prove Theorem~\ref{thm:approx} by constructing a classical CDS protocol with small correctness and privacy errors. Recall that the referee already knows $x$ and $y$. The task is to let it recover Alice's secret bit when $f(x,y)=1$, while revealing little about that bit when $f(x,y)=0$.

The idea is to give Alice two ways to prepare a message. We call one a \emph{pulse} and the other a \emph{background}. To send a secret bit of zero, Alice sends a block of backgrounds. To send a one, she replaces a single background, at a randomly chosen position, by a pulse. We develop the construction in two steps. First, we use the answers of a PIR protocol to give the referee a test that can detect a pulse on a yes-input. We then examine what the referee sees on a no-input and explain why hiding the position of the pulse protects the secret.

\paragraph{From PIR answers to a cycle.}
Fix one execution of the PIR protocol, and let $a_1,\ldots,a_m$ be its one-bit answers. Their XOR is
\[
    a_1\oplus\cdots\oplus a_m = 1\oplus f(x,y).
\]
Thus the answers contain an even number of ones on a yes-input and an odd number on a no-input. We use a cycle to turn this parity condition into a test that the referee can apply to Alice's message.

Draw a cycle with $m$ vertices, numbered $1,\ldots,m$ in order. Alice's message for this test is a string of $m$ bits,
\[
    w=(w_1,\ldots,w_m).
\]
The referee interprets this string as a proposed labeling of the cycle: it places Alice's first bit $w_1$ at vertex $1$, her second bit $w_2$ at vertex $2$, and so on. We will explain shortly how Alice chooses these bits. For now, consider how the referee checks a proposed labeling.

Each PIR answer gives one instruction for checking two neighboring labels. The first answer $a_1$ tells the referee how to compare $w_1$ and $w_2$. If $a_1=0$, the two labels should agree. If $a_1=1$, they should differ. The referee applies the same rule all the way around the cycle, using the last answer $a_m$ to compare $w_m$ with $w_1$. Writing $w_{m+1}=w_1$, the check on edge $i$ is therefore
\[
    w_{i+1}=w_i\oplus a_i.
\]
We say that a labeling \emph{closes the cycle} if it passes every edge check, including the last one back to the first vertex.

Once $w_1$ is chosen, the first $m-1$ edge checks determine all the remaining labels. The last check passes exactly when $a_1\oplus\cdots\oplus a_m=0$. Thus on a yes-input exactly two labelings pass every check, one for each choice of $w_1$. On a no-input, none do.

\paragraph{How Alice prepares a pulse or a background.}
The referee can check every edge, but Alice only needs to control one. The senders' shared randomness selects a hidden edge $k$, and the PIR construction lets Alice compute its answer $a_k$. She chooses all vertex labels except $w_{k+1}$ independently and uniformly. This leaves her free to decide whether her chosen edge passes or fails.

For a pulse, Alice sets $w_{k+1}=w_k\oplus a_k$, so edge $k$ passes. For a background, she sets $w_{k+1}=w_k\oplus a_k\oplus 1$, so edge $k$ fails. In both cases she sends the labels in vertex order. Using Bob's message, the referee can check the proposed labeling without knowing which edge Alice chose.

A background can never close the cycle, since Alice deliberately broke one edge. A pulse is uniform among the $2^{m-1}$ labelings that pass her chosen edge. On a yes-input, this set contains both closing labelings. The probability that a pulse closes the cycle is therefore
\[
    \frac{2}{2^{m-1}}=2^{2-m}.
\]
A closing certifies that Alice sent a pulse. Since the PIR protocol gives $m=O(\log n)$ answers, the chance of detecting a pulse is inverse-polynomial in $n$. Repeating the block polynomially many times therefore suffices for the referee to recover the secret on yes-inputs with small error.

\paragraph{Why hide the pulse?}
On a no-input, neither a pulse nor a background can close the cycle. This alone does not establish privacy, because the referee sees the entire labeling and can tell \emph{which} edges pass. For instance, suppose all but one edge pass. If Alice sent a background, the unique failing edge must be the one she chose. If she sent a pulse, any of the passing edges could have been her choice. The observed labeling can therefore give the referee evidence about how it was prepared, even though the cycle did not close.

This is why Alice hides the pulse at a uniformly random position among independent backgrounds. To prove privacy, we first count how many choices of the hidden edge could have produced each observed labeling under either rule. We then use this count to show that, with sufficiently many backgrounds, the referee's full transcript distributions for the two secrets are close.
    
    \subsection{The identity supplied by PIR}
    Write $N=2^n$. Alice treats her complemented truth-table row as a database of $N$ bits,
    \begin{equation}\label{eq:row}
    D_j=1\oplus f(x,j),\qquad j\in\{0,1\}^n .
    \end{equation}
    Here and below $\oplus$ denotes addition in $\F$. We use the following specific form of Ragavan's Theorem~7.17 and its query algorithm \cite[\S7.3]{ragavan}. Put $h=1+n+\binom n2$ and let $\mu(y)\in\F^h$ be the evaluations at $y$ of all square-free monomials of degree at most two, including the constant. There are $1\le R\le\lceil\log_{8/7}n\rceil+6$ and deterministic one-bit answer functions $\Ans_i$. For tables $Y=(Y_1,\ldots,Y_R)\in(\F^h)^R$, form the queries
    \begin{align}
    Q_i(Y,y)&=(Y_1,\ldots,Y_{i-1},Y_i\oplus\mu(y)), &&1\le i\le R, \label{eq:queries}\\
    Q_{R+1}(Y,y)&=(Y_1,\ldots,Y_R). &&
    \end{align}
    With $a_i=\Ans_i(D,Q_i(Y,y))$, the PIR gives the pointwise identity
    \begin{equation}\label{eq:parity}
    \bigoplus_{i=1}^{R+1}a_i=D_y=1\oplus f(x,y)\qquad\text{for every }D,y,Y .
    \end{equation}
    In Ragavan's proof the first $R$ answers are differences $g_{i-1}(y)\oplus g_i(y)$, with $g_0(y)=D_y$. The last answer is the constant $g_R$. Cancellation gives \eqref{eq:parity} for every seed. These answer functions are evaluated locally in our protocol.
    
    \subsection{How Alice knows one answer and the referee knows the list}
    Let $m=2^{\lceil\log_2(R+1)\rceil}$ and append $a_i=0$ for $R+1<i\le m$. Padding allows an exactly uniform edge index from fair bits. Let Alice and Bob share an index $K$ uniform on $\{1,\ldots,m\}$ and independent uniform tables $U=(U_1,\ldots,U_R)$. Bob sends $Y$ to the referee. If $K\le R$, he sets $Y_K=U_K\oplus\mu(y)$ and $Y_i=U_i$ elsewhere. If $K>R$, he sets $Y=U$. For each fixed $K,y$, this is a bijection from $U$ to $Y$. Thus $Y$ is uniform and independent of $K$.
    
    From $x,y,Y$, the referee computes \emph{every} $a_i$, in order, using \eqref{eq:row} and \eqref{eq:queries}. In particular the referee knows what $a_1$ is. What Bob's message conceals is the value of $K$. Alice, meanwhile, knows the value at that index without knowing $y$. For $K\le R$, the query $Q_K(Y,y)$ is exactly $(U_1,\ldots,U_K)$, because the two copies of $\mu(y)$ cancel. For $K=R+1$ she has the terminal query $U$, and at a padding index she uses zero. For example, when $K=2\le R$, Alice evaluates $\Ans_2(D,(U_1,U_2))$. The referee computes the very same bit as $\Ans_2(D,(Y_1,Y_2\oplus\mu(y)))$. Alice's labeling below can give the referee partial information about $K$, which is why privacy is proved for the joint transcript.
    
    \subsection{The cycle and the two distributions}
    The public cycle has vertices $1,\ldots,m$ and a directed edge $i$ from $i$ to $i+1$, with $m+1=1$. A labeling is a string $w=(w_1,\ldots,w_m)\in\F^m$, with $w_{m+1}=w_1$. Edge $i$ passes when
    \begin{equation}\label{eq:edge}
     w_{i+1}=w_i\oplus a_i .
    \end{equation}
    The referee says a labeling \emph{closes} when all $m$ edges pass. Starting at $w_1$, each equation fixes the next label. After one full turn the value is $w_1\oplus\bigoplus_i a_i$. Thus on a yes-input there are exactly two closing labelings, one for each choice of $w_1$. On a no-input there are none. This is the reason for complementing Alice's row in \eqref{eq:row}.
    
    Alice generates either of two kinds of labeling, using fresh fair bits. In both cases she chooses all labels except $w_{K+1}$ uniformly and independently, with indices read cyclically. She then sets
    \begin{equation}\label{eq:sample}
    w_{K+1}=
    \begin{cases}
    w_K\oplus a_K &\text{for a pulse},\\
    w_K\oplus a_K\oplus1 &\text{for a background}.
    \end{cases}
    \end{equation}
    \emph{In a single slot, Alice sends the entire labeling $w$, and Bob sends the entire table $Y$.} They do this simultaneously. Neither message explicitly gives $K$ or the type of slot. Conditional on $Y,K$, each rule in \eqref{eq:sample} is uniform on $2^{m-1}$ labelings. A background always fails at $K$. On a yes-input both closing labelings are allowed by the pulse rule, so its closing probability is
    \begin{equation}\label{eq:alpha}
    \alpha=2/2^{m-1}=2^{2-m}.
    \end{equation}
    
    \subsection{What the referee can distinguish on a no-input}
    Fix $x,y$ with $f(x,y)=0$. Let $P$ and $B$ be the pulse and background laws on $z=(Y,w)$, and let $g(z)$ count passing edges. Conditional on the observed $Y$, each possible hidden index had probability $1/m$ before the labeling was sampled. Exactly $g(z)$ choices of $K$ could have produced $w$ by the pulse rule, and $m-g(z)$ could have done so by the background rule. Consequently
    \begin{equation}\label{eq:densities}
    P(z)=\frac{2^{-Rh}g(z)}{m2^{m-1}},\qquad B(z)=\frac{2^{-Rh}(m-g(z))}{m2^{m-1}} .
    \end{equation}
    Every labeling fails some edge, so $B(z)>0$. A single pulse can still give evidence about the bit. Its likelihood ratio $L(z)=P(z)/B(z)=g(z)/(m-g(z))$ can be as large as $m-1$. Hiding its position among independent backgrounds controls that evidence.
    
    \subsection{The messages for a secret bit}
    Use $T$ independent blocks of $M$ slots. If $s=0$, Alice uses a background in every slot. If $s=1$, she chooses one position uniformly in each block and uses a pulse there, filling all other slots with backgrounds. All slot tapes and block positions are independent. Alice sends all the labelings in their fixed order. Bob sends all corresponding tables in that order and uses the same algorithm for both secrets. The referee outputs $1$ if any labeling closes, and $0$ otherwise.
    
    On a yes-input the output is always correct for $s=0$. When $s=1$ the chance that all $T$ pulses miss is $(1-\alpha)^T$. On a no-input, under the all-background law, the likelihood ratio of one block for $s=1$ versus $s=0$ is the mean $\bar L=M^{-1}\sum_{j=1}^M L(z_j)$. Its terms are independent, with $\E_B L=1$ and $\E_B L^2\le m$ by \eqref{eq:densities}. Hence $\E\bar L^2\le 1+m/M$. The full likelihood ratio is the product of $T$ independent copies of $\bar L$. Cauchy--Schwarz gives
    \begin{equation}\label{eq:blocktv}
    \TV(\rho_0,\rho_1)\le\tfrac12\sqrt{(1+m/M)^T-1}\le\tfrac12\sqrt{\exp(Tm/M)-1}.
    \end{equation}
    Set $T=\lceil \ln(100)/\alpha\rceil$. Let $M$ be the smallest power of two satisfying $M\ge 10^4 mT$. Both errors are at most $1/100$. One slot communicates $Rh+m$ bits and uses $Rh+\log_2m+m-1$ fair bits. Each block uses another $\log_2 M$ fair bits for its position, which can be drawn for either secret. There are $TM=O(m4^m)$ slots. Since $m<2(R+1)$ and
$R\le \log_{8/7} n+O(1)$, we have
\[
    4^m=O\!\left(n^{\log_{8/7}16}\right).
\]
Each slot costs $O(n^2\log n)$ bits of communication and shared
randomness. Since $m=O(\log n)$, the total communication and the
number of shared fair bits are each
\[
    O\!\left(n^{2+\log_{8/7}16}(\log n)^2\right).
\]
As $2+\log_{8/7}16<23$, both costs are $O(n^{23})$.
This proves Theorem~\ref{thm:approx}. Applying
Theorem~\ref{thm:exact} adds a factor of $O(n)$, giving the
$O(n^{24})$ bound for perfect disclosure.
    
    \section{Perfect classical disclosure at linear overhead}\label{sec:perfect}
    We now start with any protocol satisfying the hypotheses of Theorem~\ref{thm:exact}. We first reduce the two errors enough that a single choice of tape works on all authorized inputs simultaneously. Replacing the exceptional tapes gives exact correctness. The remaining leakage is so small that we can cancel it on the rare event that a shared guess of Bob's input is correct.
    
    \subsection{Reduce both errors with a linear number of copies}
    We use the amplification construction of Applebaum, Arkis, Raykov, and
Vasudevan \cite[Sec.~5, proof of Thm.~12]{aarv}. We specialize their
proof to a one-bit secret held only by Alice and give explicit parameters
so that we can track the shared randomness and the error bound needed
in the next step. Take $l=200(n+1)$. Fix two nested binary linear codes $C_0\subset C\subset\F^l$ of dimensions $l/2$ and $l/2+1$, respectively, such that
    \begin{equation}\label{eq:codes}
    d(C)>l/10,\qquad d(C_0^\perp)>l/10 .
    \end{equation}
    To see existence, choose a uniformly random nested pair of the stated dimensions. Both $C$ and $C_0^\perp$ are marginally uniform subspaces of their respective dimensions. A fixed nonzero word belongs to a uniform $j$-dimensional subspace with probability $(2^j-1)/(2^l-1)<2^{j-l}$. There are at most $2^{H_2(1/10)l}$ words of weight at most $l/10$, where $H_2$ is binary entropy. A union bound gives probability at most $3\cdot 2^{-(1/2-H_2(1/10))l}<1$ that either distance fails. The chosen codes are public.
    
    Fix $v\in C\setminus C_0$. Alice chooses a uniform word $Z\in C_0+s v$ using $l/2$ fair bits. The parties run $l$ independent copies of the base protocol with respective secret bits $Z_1,\ldots,Z_l$. Bob's algorithm in each copy has no secret input. Write $c_*=lc$ for the total message length and $d=lr+l/2$ for the tape length.
    
    On a yes-input, the referee decodes each coordinate, finds a nearest codeword in $C$, and returns its coset bit. Conditional on the entire word $Z$, the coordinate errors are independent with probabilities at most $.01$. Fewer than $l/20$ errors guarantee recovery by \eqref{eq:codes}. Thus the error is at most $\Pr[\operatorname{Bin}(l,.01)\ge l/20]\le e^{-.04l}$.
    
    On a fixed no-input, let $\mu_0,\mu_1$ be the two full one-copy transcript laws and $\delta=\TV(\mu_0,\mu_1)\le .01$. Their pointwise minimum has mass $1-\delta$, so $\mu_b=(1-\delta)\nu+\delta\nu_b$ for probability laws $\nu,\nu_b$ and $b=0,1$ (the case $\delta=0$ is immediate). For analysis one may generate the transcripts by independently flagging coordinates with probability $\delta$. An unflagged coordinate uses the common law $\nu$ and a flagged coordinate $i$ uses $\nu_{Z_i}$. The flags are independent of $Z$. If the flagged set is $S$ with $|S|\le l/10$, the projection of $C_0$ onto $S$ is all of $\F^S$. Otherwise a nonzero linear functional annihilating this projection would give a nonzero word in $C_0^\perp$ supported on $S$, contradicting \eqref{eq:codes}. For either coset, $Z_S$ is therefore uniform. Conditional on such an $S$, even the joint law of all transcripts is identical for the two secrets. It follows that privacy error is at most $\Pr[\operatorname{Bin}(l,.01)>l/10]\le e^{-.14l}$. The two numerical tail bounds follow from the binary relative-entropy Chernoff bound. In particular, both errors are at most
    \begin{equation}\label{eq:eta}
    \eta=2^{-10(n+1)} .
    \end{equation}
    
    \subsection{Make correctness exact on every authorized input}

So far, for each authorized input pair and each secret bit, the amplified protocol decodes correctly on all but an $\eta$ fraction of the shared random tapes. We now want a stronger guarantee: every tape the senders use should work for \emph{all} authorized pairs and both secret bits. The error bound is small enough that we can achieve this by replacing a small set of tapes.

Write $N=2^n$. Call a tape $t\in\{0,1\}^d$ \emph{bad} if there is an authorized pair $(x,y)$ and a bit $s$ for which the decoder errs when the shared tape is $t$. There are at most $N^2$ input pairs and two choices of $s$. Each of these tests rules out at most an $\eta$ fraction of the tapes, so by a union bound the fraction $\beta$ of bad tapes satisfies
\[
    \beta\le 2N^2\eta<1.
\]
In particular, at least one tape passes every test. Fix such a tape $t_0$ publicly. The senders still draw a uniform $d$-bit tape. If it is good, they use it as drawn; if it is bad, they both use $t_0$ instead. They can make this decision without communication because the set of bad tapes is determined by the public truth table and protocol. Testing membership may be expensive, but it does not depend on the actual inputs or secret. Every tape used after this replacement is good, so correctness is now exact.

It remains to check how much the replacement affects privacy. Fix a forbidden pair $(x,y)$ and a secret bit $s$. Compare the original and repaired protocols using the same uniform tape in both. Their transcripts agree whenever that tape is good, so the transcript law for $s$ changes by at most $\beta$ in total variation. Before the repair, the laws for the two secrets were at distance at most $\eta$. Since each law moves by at most $\beta$, the repaired laws $\rho_0,\rho_1$ satisfy
\begin{equation}\label{eq:threshold}
    \delta=\TV(\rho_0,\rho_1)
    \le \beta+\eta+\beta
    \le (1+4N^2)\eta
    < \frac{1}{N-1}.
\end{equation}
We will use this last inequality in the privacy repair. We will also use the fact that every repaired transcript probability is still a multiple of $2^{-d}$: it is the number of original $d$-bit tapes producing that transcript, divided by $2^d$.
    
    \subsection{Cancel the remaining leakage with a hidden guess}
    The following is a classical implementation of Grinko's exact privacy repair \cite[Lem.~7]{grinko}. Let the senders share a uniform guess $\hat y\in\{0,1\}^n$. It is correct with probability $1/N$. We want the referee to receive an ordinary transcript on a miss, and a correction transcript on a hit, while keeping the hit indicator hidden.
    
    Fix a forbidden pair $(x,y)$. Regard the laws as vectors on the $c_*$-bit transcript space, and write $\rho_1-\rho_0=\Delta_+-\Delta_-$ for the pointwise positive and negative parts. Each has mass $\delta$. For a public point mass $\omega$ on that space, set
    \begin{align}
    \sigma_0&=(N-1)\Delta_+ +[1-(N-1)\delta]\omega, \label{eq:correction}\\
    \sigma_1&=(N-1)\Delta_- +[1-(N-1)\delta]\omega. \notag
    \end{align}
    These are probability laws by \eqref{eq:threshold}. The excess mass of $\rho_1$ on any set is canceled by the extra mass assigned to $\sigma_0$ there. More precisely,
    \begin{equation}\label{eq:mixture}
    \frac{N-1}{N}\rho_0+\frac1N\sigma_0
    =\frac{N-1}{N}\rho_1+\frac1N\sigma_1 .
    \end{equation}
    For an authorized pair define $\sigma_s=\rho_s$. In every case $\sigma_s$ has all masses in $2^{-d}\mathbb Z$, since $\Delta_+$ and $\Delta_-$ do. Thus $d$ fresh fair bits suffice to sample a correction exactly. Alice can compute the correction law at $(x,\hat y)$ using her own $x$, the guess, and the public algorithms.
    
    \subsection{The messages that keep the guess hidden}
    Let $A,B$ be the ordinary messages produced by the tape-corrected protocol on the actual inputs, of lengths $a,b$ with $a+b=c_*$. Alice forms two candidate strings in $\{0,1\}^{c_*}$,
    \begin{equation}
    V_0=(A,0^b),\qquad V_1\sim \sigma_s(x,\hat y).
    \end{equation}
    The latter uses fresh coins. Independently share uniform $c_*$-bit pads $K_0,K_1$ and a fair swap bit $u$. Alice sends an ordered pair $(C_0,C_1)$ determined by
    \begin{equation}
     C_u=V_0\oplus K_0,\qquad C_{1-u}=V_1\oplus K_1 .
    \end{equation}
    Bob computes $e=\mathbf1_{\{\hat y=y\}}$ and sends $(J,H)$ where
    \begin{equation}
     J=u\oplus e,\qquad H=
     \begin{cases}K_0\oplus(0^a,B)&e=0,\\ K_1&e=1.\end{cases}
    \end{equation}
    The referee forms $W=C_J\oplus H$ and applies the ordinary decoder to $W$. On a miss $W=(A,B)$, and on a hit $W=V_1$. The guess is independent of the ordinary transcript. Thus the law of $W$ is the mixture in \eqref{eq:mixture} on a forbidden pair and is $\rho_s$ on an authorized pair.
    
    For privacy one must also account for the other messages the referee saw. Conditional on the guess, $V_0,V_1$ and $B$, the three quantities $(J,H,C_{1-J})$ are independent uniform strings of lengths $1,c_*,c_*$. Indeed the swap randomizes $J$, the selected pad randomizes $H$, and the unused pad randomizes $C_{1-J}$. Their conditional law is constant, hence they are independent of $W$. The full transcript is in bijection with $(W,J,H,C_{1-J})$. Equation~\eqref{eq:mixture} proves exact privacy for the full transcript, and correctness follows from the good-tape decoder.
    
    This last implementation communicates $3c_*+1$ bits. It uses $2d+2c_*+n+1$ fair bits for the ordinary protocol, correction sample, pads, guess and swap. Substituting $c_*=lc$ and $d=lr+l/2$ proves Theorem~\ref{thm:exact}.
    
    \section{What carries over to quantum secrets}\label{sec:quantum}
    There are two ways to obtain perfect CDQS here. One can encrypt a qubit and disclose its two key bits using the perfect \emph{classical} protocol just proved. One can also start with an approximate \emph{quantum} protocol and make that protocol perfect at linear overhead. The second statement is useful when the starting quantum protocol is cheaper for the predicate of interest.
    
    \subsection{From perfect classical CDS to quantum disclosure and routing}

We use the reduction of Allerstorfer et al.~\cite[Thm.~22]{abmsv}
to disclose a quantum secret using classical CDS. The idea is to send
the referee an encrypted qubit and use classical CDS to disclose its
decryption key.

Let $Q$ be Alice's secret qubit. Alice draws two independent uniform
bits $u,v$, applies the Pauli operator $X^u Z^v$ to $Q$, and sends
the encrypted qubit to the referee. Alice and Bob run two independent
copies of the perfect classical CDS protocol for $f$, one with secret
bit $u$ and the other with secret bit $v$. On an authorized input
pair, the referee recovers both bits and inverts the Pauli operator.
This restores the original qubit together with its entanglement with
any reference system.

On a forbidden input pair, perfect privacy and independence of the two
CDS copies imply that the joint classical transcript has the same
distribution for every key $(u,v)$. Thus, even conditioned on the
transcript, the key is uniform. For any reference system $R'$ and any
input state $\tau_{QR'}$, averaging over the key gives
\begin{equation}
    \frac14\sum_{u,v\in\{0,1\}}
    (X^u Z^v\otimes I_{R'})\,\tau_{QR'}\,
    (X^u Z^v\otimes I_{R'})^\dagger
    = \frac{I_Q}{2}\otimes\tau_{R'}.
\end{equation}
The referee's entire view, consisting of the classical transcript and
the encrypted qubit, is therefore independent of the secret. Combining
this reduction with our classical CDS bound gives the following
consequences.

\begin{corollary}[Polynomial-cost quantum disclosure and routing]
\label{cor:polynomial-cdqs-routing}
For every predicate $f$ on two $n$-bit inputs, there is a perfect
one-qubit CDQS protocol using one transmitted qubit, polynomially many
classical bits of communication, and polynomially many shared random
bits. Both $f$-routing and $f$-measure$(I,H)$ admit perfect protocols
with polynomial entanglement and communication.
\end{corollary}

\begin{proof}
The protocol above sends one qubit and uses two copies of the perfect classical CDS protocol from Corollary~\ref{cor:main}. This gives the claimed CDQS resources. The CDQS-to-routing reduction of Allerstorfer et al.~\cite[Thm.~23]{abmsv} preserves zero error and gives an
$f$-routing protocol with polynomial entanglement and communication.

For $f$-measure$(I,H)$, the task is to measure a qubit in the
computational or Hadamard basis, as specified by $f(x,y)$, and make the outcome available to both parties. The reduction of Bluhm et al.~\cite{nlqccomplexity} uses one routing instance for $f$ and one for its complement. Since our routing bound holds for every predicate, both instances are exact and have polynomial cost.
\end{proof}

This recovers May's polynomial upper bound on the entanglement and communication required for $f$-routing~\cite{may}. Our construction obtains zero error by starting from perfect classical CDS. A perfect polynomial-cost routing protocol was also obtained in~\cite{grinko}.

The routing bound has further consequences for non-local quantum computation. For any fixed target accuracy, the reductions of Bluhm et al.~\cite{nlqcbeyond} give polynomial-cost protocols for choosing, according to $f(x,y)$, between any two fixed single-qubit measurement bases. On a fixed number of target qubits, they also give
polynomial-cost protocols for applying a Clifford unitary conditioned on $f(x,y)$, and more generally for applying any fixed unitary of the form $U=C_1DC_0$ under the same classical control, where $C_0,C_1$ are Clifford unitaries and $D$ is diagonal.
    
    \subsection{Starting with an approximate CDQS}
    For a quantum protocol write $c_q$ for the total number of message qubits and $e_q$ for the number of qubits comprising the shared resource state. Count a classical bit as one qubit for this bound. Correctness means that the message channel followed by recovery is close in diamond norm to the identity. Privacy means that the message channel is close in diamond norm to a constant channel. Exactness is equality of channels, including on inputs entangled with a reference.
    
    \begin{proposition}\label{prop:quantum}
    A one-qubit CDQS for $f$ with both diamond-norm errors at most $1/100$ can be converted into a perfect one-qubit CDQS for $f$, using $O((n+1)(c_q+e_q+1))$ qubits of total communication and shared resource. The senders retain the simultaneous-message format.
    \end{proposition}
    Grinko proves perfect polynomial CDQS for every $f$ in Corollary~2 of \cite{grinko}. His proof combines the exact privacy repair with quantum channel complementation, starting from an unambiguous decoder \cite[Lemmas~7--8 and Prop.~9]{grinko}. Proposition~\ref{prop:quantum} is a deduction using his repair twice. We give the intermediate channels to explain why it also works for a starting decoder that can output a wrong bit. The replacement of bad \emph{classical} tapes in Section~\ref{sec:perfect} has no role here.
    
    \begin{proof}
    \emph{Amplify a classical key bit.} Restrict the qubit input to $|0\rangle$ and $|1\rangle$. On a yes-input measure the recovered qubit in that basis. With the unhalved diamond norm, the maximum decoding error and, on a no-input, the trace distance $\frac12\|\rho_1-\rho_0\|_1$ of the two full message states are each at most $1/100$. Use the nested codes in \eqref{eq:codes} with $l=200(n+1)$. To encode $s$, Alice draws a uniform word $Z\in C_0+sv$, where $v\in C\setminus C_0$, and the parties run independent copies of the protocol on its $l$ bits. On a yes-input, the coordinate errors are independent given $Z$, so the same binomial tail bound gives nearest-codeword decoding error at most $\epsilon=2^{-l/20}$.
    
    On a fixed no-input, let $\Omega_s$ be the average of $\bigotimes_i\rho_{Z_i}$ for secret $s$. Write $\rho_{Z_i}=\rho_0+Z_i\Delta$, where $\Delta=\rho_1-\rho_0$. In the tensor expansion, the term with $\Delta$ in positions $S$ has coefficient $\Pr[Z_i=1\text{ for all }i\in S]$. For $|S|\le l/10$, the dual distance in \eqref{eq:codes} makes $Z_S$ uniform for either secret, so these terms cancel in $\Omega_0-\Omega_1$. Each remaining coefficient differs by at most one. Since $\|\rho_0\|_1=1$ and $\|\Delta\|_1\le 1/50$, multiplicativity of the trace norm on tensor products gives
    \begin{equation}
    \begin{aligned}
     \tfrac12\|\Omega_0-\Omega_1\|_1
     &\le \sum_{k>l/10}\binom{l}{k}50^{-k}\\
     &\le 10^{-l/10}(6/5)^l\\
     &\le 2^{-l/20}.
    \end{aligned}
    \end{equation}
    The second inequality follows by multiplying each summand by $10^{k-l/10}\ge1$ and applying the binomial theorem. The last uses $(6/5)^{20}<50$. Thus both errors are at most $\epsilon=2^{-10(n+1)}$, at combined cost $O((n+1)(c_q+e_q+1))$.
    
    \emph{Repair privacy and encrypt a qubit.} Grinko's Lemma~7 applies to quantum messages for a \emph{classical bit}. When their trace distance on a given input is at most $1/(N-1)$, his hidden-guess construction makes the two states exactly equal there. It preserves the available decoding statistics on the other inputs. The correction uses the positive and negative spectral parts of $\rho_1-\rho_0$, just as \eqref{eq:correction} uses the positive and negative parts of a signed distribution. Apply the lemma on $f=0$. Encrypt a qubit under a uniform Pauli key and disclose its two bits with independent copies of this repaired protocol. The resulting qubit channel $\mathcal N$ is exactly constant on $f=0$. On $f=1$ its recovered channel is a mixture of Pauli errors with total probability at most $2\epsilon$ on a nonidentity Pauli. Indeed the key-decoding experiment is independent of the plaintext, and either key bit is wrong with probability at most $\epsilon$. Hence recovery has diamond-norm error at most $4\epsilon$.
    
    \emph{Exchange correctness and privacy.} Purify the shared resource, assigning a purification to one sender if necessary, and dilate the two local operations to isometries. Sending both local environments to the referee realizes the complementary channel $\mathcal N^c$. Information--disturbance duality in the CDQS model \cite[Thm.~10]{asadi} gives exact recovery from $\mathcal N^c$ whenever $\mathcal N$ is constant. When $\mathcal N$ has recovery error at most $4\epsilon$, its complement is within $4\sqrt{\epsilon}$ in diamond norm of a constant channel. Thus $\mathcal N^c$ discloses for the \emph{complementary} predicate $1-f$, with exact recovery on $f=0$ and small leakage on $f=1$.
    
    \emph{Repair the other side and return to $f$.} Restrict $\mathcal N^c$ to the two basis states. Their trace distance on $f=1$ is at most $4\sqrt{\epsilon}<1/(N-1)$. Apply Grinko's Lemma~7 on these inputs. It leaves exact bit decoding available on $f=0$, so we now have perfect bit disclosure for $1-f$. Disclose two independent Pauli key bits with this protocol to obtain perfect \emph{qubit} disclosure for $1-f$. A final complementation exchanges exact recovery and exact privacy, yielding perfect CDQS for $f$.
    
    Each use of Grinko's lemma on $m'$ message qubits requires $O(m'+n)$ additional resource qubits and $O(m'+1)$ message qubits. For complementation, a local channel with $a'$ input qubits and $b'$ output qubits admits a dilation with at most $a'+b'$ environment qubits. The number of repairs, encryptions and complementations after amplification is constant. Their cost therefore fits the claimed bound.
    \end{proof}
    
    \bibliographystyle{alpha}
    \bibliography{bibliography}
    
    \end{document}